\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amssymb,amsmath,amsthm,mathtools,graphicx,booktabs,longtable,array,tabularx,xcolor,enumitem,fancyvrb,fvextra,adjustbox}
\usepackage[unicode,hidelinks,pdfauthor={Li Haoye}]{hyperref}
\hypersetup{bookmarksnumbered=true,pdftitle={Hurwitz generation of the split and twisted finite groups of type E6}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]

\theoremstyle{definition}

\title[Hurwitz generation in type E6]{Hurwitz generation of the split and twisted finite groups of type \(E_6\)}
\author{Li Haoye}
\begin{document}
\begin{abstract}
For either rational form of type \(E_6\) over a field of order \(q\), the finite simple group and the group of simply connected type are Hurwitz precisely when \(q>2\) and the characteristic differs from seven. We treat the binary twisted group by a fixed-product count and distinguish the published subgroup analysis from a report of unpublished computations. For positive cases we use curves of triangle pairs, tests on the minuscule and adjoint modules, and finite certificates. In large characteristic a single quartic supports both rational forms via two different descents.
\end{abstract}
\maketitle
\tableofcontents
\section{The two rational structures}\label{sec:theorem}

A Hurwitz pair in a group generates it and has orders \(2,3\), with product of order seven. We distinguish prescribed orders upstairs from orders modulo the centre. The distinction matters even for a simply connected group with centre of odd order. In characteristic seven the possible failure is at the middle generator. In the twisted group over the field of two elements the obstacle is different: the largest structure constant permits many pairs but very little room for generation.

Let \(q=p^f\), \(k=\mathbb F_q\), and let \(\mathbf G\) be the pinned simply connected group of type \(E_6\) over \(\bar k\). Write \(F_q\) for split Frobenius and \(\tau\) for the commuting graph involution. According as \(\varepsilon=+1,-1\), put \(F=F_q,\tau F_q\), respectively, and write
\[
S=\mathbf G^F,\qquad G=S/Z(S),\qquad \Delta=\langle x,y\mid x^2=y^3=(xy)^7=1\rangle.
\]
Here \(\Delta\) is perfect by abelianization. Graph automorphisms refer to the algebraic group, even when they cannot act by linear conjugation in our chosen realization.

\begin{theorem}\label{main}
For either sign the following equivalence holds:
\[
 \Delta\twoheadrightarrow G\quad\Longleftrightarrow\quad
 \Delta\twoheadrightarrow S\quad\Longleftrightarrow\quad q>2,\quad p\ne7 .
\]
In every positive case one pair in \(S\) works in both groups.
\end{theorem}
This does not assert that every pair lifts with all three orders unchanged. Nor are we asking for generation of exceptional Schur covers other than \(S\).

\begin{lemma}\label{lift}
We have \(d=|Z(S)|=(3,q-\varepsilon)\). Each generating pair in \(G\) of the required type has a unique lift \(X,Y\) satisfying \(X^2=(XY)^7=1\). It generates \(S\), with \(Y^3\in Z(S)\).
\end{lemma}
\begin{proof}
For the centre and perfectness see \cite[\S3]{Pi} and \cite[Theorem 24.17]{MT}. Squaring and raising to the seventh power are bijections on the centre. Lift the first element and the product with their orders unchanged, obtaining \(X,P\), and take \(Y=X^{-1}P\). Then \(S=\langle X,Y\rangle Z(S)\), so the derived group lies in \(\langle X,Y\rangle\). Conversely a strict pair generating \(S\) cannot lose any of its three prime orders on projection, since the image would be cyclic.
\end{proof}

Normalization is equivariant. Both ordered pairs and their inner orbits correspond bijectively. Pair counts divided by the group order, however, are multiplied by \(1/d\) upstairs. If a lifted middle class has stabilizer of order \(k_0\) under central translation, there are \(d/k_0\) distinct translates. On the inverse image of \(C_G(y)\), the homomorphism \(s\mapsto Y^{-1}Y^s\) has this stabilizer as image and kernel \(C_S(Y)\). Thus
\[
|C_G(y)|=\frac{k_0}{d}|C_S(Y)|.
\]
Fixing \(xy\) fixes its unique order-seven lift. Sum over those \(d/k_0\) middle classes once each. The fixed-product counts agree, whereas \(|C_S(P)|=d|C_G(xy)|\). Normalizing by the product centralizers gives the same factor \(1/d\). In characteristic three the centre on geometric points is trivial, but the Lie algebra retains a central line.

Pierro's class restrictions \cite{Pi} lead to the first two exclusions below. We use a companion theorem for the projective obstruction in characteristic seven, and give a separate count resolving conflicting reports on the twisted binary group. The positive argument works with actual matrices. In even characteristic it uses two quite different parameter spaces. For odd characteristic the two signs share much of the geometry, but descent must respect the ordered pair. Here are the ranges checked by finite certificates and the first indices of the uniform arguments. The first three rows give exponents and the last row gives field orders.
\begin{center}
\begin{tabular}{ccccc}\toprule
 &\multicolumn{2}{c}{Split}&\multicolumn{2}{c}{Twisted}\\
\(p\)&Finite&Uniform&Finite&Uniform\\\midrule
2&2--179&180&2--15&16\\
3&1--17&18&1--15&16\\
5&1--14&15&1--10&11\\
\(\ge11\)&\(<34000\)&34000&\(<34000\)&34000\\\bottomrule
\end{tabular}\end{center}

\section{Characteristic seven and rational classes}
\subsection{The adjoint bound comes first}
Suppose \(g_1g_2g_3=1\) on \(V\), and the common fixed dimensions on \(V,V^*\) are \(a,b\). Scott's inequality is
\[
\sum_i\dim V^{g_i}\le\dim V+a+b.
\]
Indeed the map from the direct sum of the three difference images given by \(u_1+g_1u_2+g_1g_2u_3\) has annihilator the dual fixed space. Its kernel contains all triples of differences of a single vector, a space of dimension \(\dim V-a\).

Let \(p=7\). Assume strict generation, for either sign. Neither the adjoint module \(L\) of dimension 78 nor the minimal module \(M\) of dimension 27 nor their duals have fixed vectors. Write \(d_V(g)=\dim V^g\). By \cite[Tables 3,4 and Lemmas 11--14, pp.~6--7]{Pi} and the geometric torus enumeration of \cite[Lemma 1]{flags}, the involution has \((d_L,d_M)=(38,15)\) or \((46,11)\), and a noncentral element of order three has \(d_L\in\{24,30,36\}\). Twisting can only restrict these geometric possibilities. The Jordan blocks of \(XY\) have length at most seven. On \(L\),
\[
46+24+12>78,\qquad38+30+12>78.
\]
Thus \(d_L(X)=38\) and \(d_L(Y)=24\). Only now can we use \(d_M(X)=15\). All three eigenvalues of \(Y\) have multiplicity nine and the product has at least four blocks. But \(15+9+4>27\). For the twisted sign this also excludes \(G\), since \(3\nmid7^f+1\).

\subsection{The lift of order nine}
In the split case a nontrivial central cube gives \(Y\) of order nine. By \cite[Lemma 1]{flags} its three eigenvalues are the three cube roots of that scalar with multiplicities \(7,10,10\). Frobenius fixes the unique eigenvalue of multiplicity seven, so \(9\mid7^f-1\), whence \(3\mid f\). We invoke Theorem A of \cite{flags}, which excludes generation of the split \emph{simple quotient} for every \(q=7^f\). We explain the counting step of that theorem to clarify what is used beyond strict non-generation.

Fix one nontrivial cube. Each of the three allowed spectra has a reducible realization over \(\mathbb F_{343}\). Adjoining compatible parabolic flags gives finitely many geometric orbits of the adjoint algebraic group. If Frobenius over 343 has permutation order \(h\) on this set, take \(q=343^{hj}\). Each orbit has a rational point by Lang's theorem. For its finite stabilizer \(A\), rational orbits correspond to twisted classes in \(A\), with total mass
\[
\sum_{[a]_{F_q}}\frac{1}{|C_A(aF_q)|}
 =\frac{1}{|A|}\sum_{[a]_{F_q}}|[a]_{F_q}|=1.
\]
The denominator for this count is the order of the full rational adjoint group. The stabilizer acts on the flags above an unflagged point. Thus one counts geometric orbits of flagged objects before summing the rational masses. The seven-adic limit of the flagged character formula gives the exact integer \(12-9+0=3\). Each of the three known orbits has a flag above it. A generating pair, absolutely irreducible on the minimal module, would require another orbit. Replacing \(P\) by \(P^{-1}\) while fixing \(X\) reverses the cube, since \(XP^{-1}=XY^{-1}X\), without changing the group.

\subsection{A qualification concerning the twisted congruences}
Here is a class calculation independent of the positive constructions. For \(p\ne7\), enumerate the nonzero simple-coroot coordinates modulo seven. To apply reflection \(i\), subtract the pairing with simple root \(i\) from coordinate \(i\). Closing under all six reflections, starting each time at the least unvisited vector, gives 76 orbits. The graph automorphism is minus the longest Weyl element, so the effective power is \(r=-q\). With names as in \cite[Lemma 3.5 and Table 5, pp.~763--764]{Pi} we get the following multiplicities, starting at exponent zero, for one representative per family.
\begin{center}\begin{tabular}{ccccc}\toprule
Class&Spectrum&\(d_L\)&Geometric classes&Allowed \(r\bmod 7\)\\\midrule
7K&2641653&16&6&1\\7M&3364335&14&6&1\\7N&3444444&12&1&all units\\7O&5434434&12&3&\(1,6\)\\\bottomrule
\end{tabular}\end{center}
Count residues by pairing with weights; for \(d_L\) add six to the number of roots pairing to zero. Test the unit multiples for membership in the marked orbit. Connectedness of semisimple centralizers in the simply connected group and Lang's theorem give one rational class per stable geometric class. In particular the 7O representative \((0,0,0,1,2,4)\) is conjugate to its negative.

For odd \(p\ne3,7\), the less frequent eigenvalue for 3F is a primitive ninth root. The twist inverts it, requiring \(q\equiv-1\bmod9\). The same enumeration modulo nine restricted to vectors whose triples give a prescribed nontrivial central element verifies sufficiency for the single class. Central translation permutes the three minority positions transitively. Together with inversion stability for 7O this retains \emph{both} \(q\equiv8,62\bmod63\) in a test using just these classes and fixed dimensions. For instance 71 lies in the former residue. This supplements the last line of Table 5 in \cite{Pi}. It implies neither the product condition nor generation.

\section{The binary groups}\label{binary}
For \(E_6(2)\) use \cite[Theorem 1]{P2}. For \(G={}^2E_6(2)\) there is a discrepancy in the literature. Pierro \cite[p.~754, preprint p.~2]{Pi} reports a positive answer attributed to unpublished structure-constant work of Norton. Wilson's allocation for the largest entry \cite[\S\S14.3--14.8, pp.~19--20]{W} leaves no remainder, and he also discusses sampling. We have neither Norton's manuscript nor the original calculation and cannot identify the source of the discrepancy. We give a lower-bound argument independent of that attribution, Wilson's allocation and empirical frequencies. The published subgroup information, character tables and standard representations used below remain inputs.

\subsection{A fixed-product threshold}
Count ordered pairs \(x\in a^G,y\in b^G\) with \(xy=z\), identifying neither inverses nor interchanges. Frobenius' formula and the corresponding mass are
\[
n_z=\frac{|G|}{|C_G(a)||C_G(b)|}\sum_{\chi\in\mathrm{Irr}(G)}\frac{\chi(a)\chi(b)\chi(z^{-1})}{\chi(1)},\qquad m=n_z/|C_G(z)|.
\]
The mass equals the count allowing the product to vary in its class, divided by \(|G|\). In the ordinary table \texttt{2E6(2)} of CTblLib 1.3.7, select the indicated columns, invert the product column and sum in the cyclotomic field. Eleven of the eighteen entries vanish. The others are
\begin{center}\small\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccc}\toprule
Classes & Fixed-product count & Mass\\\midrule
2A 3A 7A & 7 & 1/20160\\
2B 3A 7A & 294 & 1/480\\
2B 3B 7B & 315 & 15/56\\
2C 3A 7A & 6615 & 3/64\\
2C 3B 7B & 6321 & 43/8\\
2C 3C 7A & 517440 & 11/3\\
2C 3C 7B & 128968 & 329/3\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}
In alphabetical class order the three lists of centralizer orders are
\[
\begin{gathered}
19287151938109440,\ 24352464568320,\ 57982058496;\\
27590492160,\ 1567641600,\ 10077696;\qquad 141120,\ 1176 .
\end{gathered}
\]
Thus all the classes are invariant under \(A=\operatorname{Aut}(G)\), with \(|A:G|=6\) by \cite[\S\S2--4]{W}. Each generating pair has trivial pointwise stabilizer, so its orbit has mass six. Only the last entry can accommodate such an orbit. As the inner group is transitive on products in 7B, fixing \(z\) in that class multiplies a mass by 1176 to give the pair count. A generating orbit requires \(6\cdot1176=7056\) pairs there.

\subsection{Twelve disjoint orbits in a Fischer subgroup}
Suppose a triangle image \(H\) has elements of orders seven and thirteen and either contains an element of order eleven or has order 1092. Then \(C_A(H)=1\). Indeed a 13-element is self-centralizing up to its own cyclic group, so a nontrivial inner centralizer would force \(H\) into that group. A nontrivial stabilizer would now inject into the outer group and contain an outer element of order two or three. Among the fixed groups in \cite[\S\S3--4]{W} only \(F_4(2),{}^3D_4(2):3\) have order divisible by 13. Neither has an 11-factor. In the case left over, \(|H|=1092\), so inside \(F_4(2)\) it would be proper. The only maximal subgroups there with both 7 and 13 are two classes of the latter (order 634023936). Perfectness forces \(H\) into \({}^3D_4(2)\), whose maximal subgroup orders in CTblLib are
\[
258048,86016,12096,3024,2352,1296,1176,216,52 .
\]
None is divisible by 1092. In particular each such pair has mass six in its full orbit and lies in the last entry. The normalizer of its image need not be its pointwise stabilizer.

Use one \(Fi_{22}<G\) from \cite[\S11]{W}. In the right permutation action \texttt{F22G1-p3510B0} of AtlasRep 2.1.8 with standard generators \(a,b\), set
\[
X=(bbabababbabbabbabbabababbabababba)^6,\qquad Y=(babbabababbabababbabababbabbaba)^3.
\]
For each record in Appendix~\ref{words} take \(x=X^{w_i}\), \(y=Y\) except that \(y=Y^2\) for record 12. Verify the orders and put \(s=xy,t=xy^2\). The first three test words are
\[
ttttssssssssssststs,\qquad ssssttstttsstssstst,\qquad sttttssstttsstsssts
\]
The last two columns give the first indices, starting at one, of orders 13 and 11.
\begin{center}\small\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccccc}\toprule
Record & Image order & First three orders & 13 & 11\\\midrule
0 & \(\lvert Fi_{22}\rvert\) & 4, 8, 21 & 7 & 5\\
1 & \(\lvert Fi_{22}\rvert\) & 15, 6, 15 & 6 & 5\\
2 & 1092 & 7, 3, 7 & 13 & ---\\
3 & \(\lvert Fi_{22}\rvert\) & 4, 12, 13 & 3 & 8\\
5 & \(\lvert Fi_{22}\rvert\) & 15, 8, 13 & 3 & 12\\
6 & \(\lvert Fi_{22}\rvert\) & 15, 6, 12 & 4 & 15\\
7 & 1092 & 3, 3, 13 & 3 & ---\\
8 & \(\lvert Fi_{22}\rvert\) & 12, 20, 13 & 3 & 14\\
9 & 1092 & 7, 7, 3 & 9 & ---\\
10 & \(\lvert Fi_{22}\rvert\) & 15, 13, 16 & 2 & 8\\
11 & \(\lvert Fi_{22}\rvert\) & 21, 12, 12 & 5 & 10\\
12 & \(\lvert Fi_{22}\rvert\) & 12, 13, 9 & 2 & 11\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}
Here \(|Fi_{22}|=64561751654400\). The triples distinguish all twelve orbits even under \(A\). The orders of words are least common multiples of cycle lengths. For rows 2,7,9 start with the identity, adjoining every new right product with a generator until closed. This computes the group since it is finite. The other orders can be found as products of successive orbit lengths down a point stabilizer chain, but the two prime divisors suffice for those rows. Thus the mass is at least \(12\cdot6=72\), giving at least 84672 pairs with fixed product.

\subsection{Counting subgroups of order 504 with a marked involution}
\paragraph{Projection.}
Take \(t\in2A,\ P=C_G(t)\). By \cite[pp.~3--5 and \S10.2]{W} and \cite[p.~4]{C2}, its normal extraspecial group \(Q\) has order \(2^{21}\) and centre \(\langle t\rangle\), with quotient \(U=\mathrm{PSU}_6(2)\). In \(S_3\times U<G\) an involution of the first factor centralizes an 11-element, so belongs to 2A. The second factor meets \(Q\) trivially and \(2^{21}|U|=|P|\), giving
\[
P=Q\rtimes U,\qquad P/\langle t\rangle=V\rtimes U,\quad V=Q/\langle t\rangle\simeq\mathbb F_2^{20}.
\]

Embed \(L=\mathrm{SL}_2(8)\) in \(U\) via the binary space \(W=\mathbb F_8^2\) with alternating form the absolute trace of the determinant. The trace pairing is nondegenerate. The same Gram matrix over \(\mathbb F_4\) gives a Hermitian form, and the image has determinant one with trivial scalar intersection.

Commuting with upper and lower unipotents of parameter one forces a binary endomorphism to have equal diagonal blocks and zero off-diagonal blocks. All parameters then force the common block to be field multiplication. The commutant over \(\mathbb F_4\) is therefore \(\mathbb F_8\otimes\mathbb F_4=\mathbb F_{64}\), with adjoint fixing \(\mathbb F_8\) and squaring on \(\mathbb F_4\), hence raising to the eighth power. The two conditions
\[
\alpha^9=1,\qquad \mathrm N_{64/4}(\alpha)^2=\alpha^{42}=1.
\]
leave only scalars. Projective commutation gives a character of \(L\), necessarily trivial. Thus \(C_U(L)=1\) and \(|N_U(L)|\le3\cdot504\). Indeed automorphisms act faithfully on the nine Sylow two-subgroups since the inner action is faithful. After composing with an inner automorphism, sharp triple transitivity allows us to fix infinity, zero and one. The permutation normalizes translations and dilations, hence is additive and multiplicative. There are only three possibilities.

\paragraph{All graphs and their lifts.}
The action of \(U\) on \(V\) is nontrivial. Otherwise its action on \(Q\) factors through the abelian group \(\operatorname{Hom}(V,\langle t\rangle)\) and is trivial, contrary to the 11-normalizer of order 330 in \cite[p.~4]{W}. There is a nontrivial composition factor over the algebraic closure by perfectness. Pull back to \(\mathrm{SU}_6(2)\) and use Steinberg restriction \cite[Theorem 2.3]{St}. Two nonzero restricted labels give at least three coordinate levels, hence orbit size at least \(6!/(4!1!1!)=30\). The fundamental weights give exterior powers of dimensions \(6,15,20,15,6\), of which only the third kills the central subgroup of order three. This accounts for all of \(V\). On \(L\) we can therefore compute fixed points and cocycles with the binary matrices of \(\bigwedge^3 W\), since scalar extension does not change linear ranks.

Take \(\alpha^3+\alpha+1=0\). Generate the 504 matrices by interchange of coordinates, upper transvection of parameter one and the diagonal with entries \(\alpha,\alpha^{-1}\). Use third minors for \(\rho\). With 60 binary unknowns for the values on these generators, propagate from zero at the identity on a spanning tree and impose on every directed edge
\[
d(gs)=d(g)+\rho(g)d(s).
\]
Induction on words proves sufficiency. The 1512 edges give 30240 rows of rank 34, and stacking the three differences from identity gives rank 20. Thus
\[
V^L=0,\quad \dim Z^1(L,V)=26,\quad \dim B^1=20,\quad \dim H^1=6.
\]
One can also see the needed lower bound without the rank computation. Over the closure the natural six-space splits into three conjugate two-spaces. In the exterior cube, taking two dimensions from one and one from another supplies each two-space twice. The remaining tensor of dimension eight has just two diagonal zero weights, corresponding to taking all first or all second coordinates. Upper and lower unipotents have no common fixed vector in that plane. On the natural two-space let \(Q_0(u,v)=uv\). Then \(w\mapsto\sqrt{Q_0(g^{-1}w)-Q_0(w)}\) is a linear functional and gives a dual cocycle. A coboundary would make \(Q_0\) invariant after adding the square of a linear form. Transitivity on nonzero vectors and quadratic homogeneity would force that form of degree two to vanish, impossible by polarization. Self-duality and the six summands give at least six cohomology dimensions.

For a fixed projection we count all \(2^{26}\) graphs, without quotienting by coboundaries. The inverse image of each graph in \(P\) is a central extension of \(L\) by two. On the additive group of order eight below a Sylow two-subgroup, squaring lifts gives a binary function of degree at most two, as the commutators are central and bilinear. Order-seven dilations force constancy off zero. A polynomial of degree at most two in three bits has even weight, so all squares vanish and the Sylow subgroup is elementary abelian. Induce a linear character taking \(t\) to \(-1\). The index 63 is odd, so the determinant is \(-1\) at \(t\). Its kernel is a complement, unique since \(L\) has no quotient of order two. For every resulting \(H\simeq L\), projecting successively and using \(C_U(L)=1\) and \(V^L=0\) gives
\[
C_P(H)=\langle t\rangle.
\]

\paragraph{Removing the marks.}
Enumerating involutions and elements of order three in \(L\), testing the seventh power of their product, gives 504 pairs for each of the three order-seven classes. All generate \(L\). A perfect image has order divisible by 42, and its two-part cannot be two since the regular involution would be odd. The remaining possible proper orders are 84,168,252. The first has normal Sylow seven-subgroup and soluble quotient of order twelve, the others would give subgroups of index three or two.

Here \(y=h^3\) with \(h\in H\) of order nine. Cubing all order-nine classes of \(G\) gives 3C. The product commutes with \(t\), so multiplying by \(t\) gives order fourteen, whose square lies in 7B by the power map (and the square map fixes 7B). The nonzero entries force class 2C at the first place. Take one \(U\)-class of projections with all graphs and lifts. For fixed \(t\) the pair determines its image, graph and projection. The construction is \(P\)-stable and can be transported to all marks. The marked mass is at least
\[
\frac{|G|}{|P|}\frac{|U|}{3\cdot504}\,2^{26}\frac{1512}{|G|}=32.
\]

Fix a mark \(t\) on a pair with \(k\) marks. No other mark \(t'\) commutes with it since \(C_P(H)=\langle t\rangle\). By \cite[p.~4]{W}, for \(z=xy\)
\[
C_G(z)=\langle z\rangle\times L_3(2).
\]
The centralizer of \(H\) meets the first factor trivially and embeds in the second. Its possible nonidentity orders are \(2,3,4,7\). The normalizer of a seven-subgroup in the second factor has order 21 (48 elements of order seven). If \(tt'\) has order four its square is an involution commuting with \(t\), different from \(t\) since \(t\) inverts \(tt'\). Order seven would put an involution in its normalizer. Thus \(t'\mapsto tt'\) injects the extra marks into elements of order three centralizing the pair. For \(a=tt'\) of order three, \(az\) has order 21 and \((az)^7=a\). The seventh-power map on these order-21 classes puts the elements in 3A.

Count these \emph{elements}. For \(a\in3A\) we have \(C_G(a)=\langle a\rangle\times U\) by \cite[p.~5]{W}. Perfectness puts \(H\) in \(U\). In particular its ninth-order cube root \(h\) of \(y\) lies in \(U\), so the cubes of order-nine classes of \(U\) put \(y\) in 3b there. In \texttt{U6(2)} the column of centralizer order 46656 gives masses \(0,0,1\) with the three involution classes and the unique class of order seven. There are exactly \(|U|=9196830720\) such pairs, with no requirement on their image. The excess mass is at most
\[
\frac{|G|}{3|U|}\frac{|U|}{|G|}=\frac13.
\]
The unmarked mass is at least \(95/3\), giving at least \(1176\cdot95/3=37240\) pairs at fixed product. No assumption on fusion of subgroups in \(G\) was needed.

\subsection{An image of order 168}
In the AtlasRep representation \texttt{3TE62G1-f4r27B0} of \(3.G\) over \(\mathbb F_4\), take the standard matrices \(a,b\) and set
\[
X_0=(abbabbababababababab)^3,\qquad Y=b.
\]
Read each line from the left, starting anew at \(X_0\) and replacing \(X\) by \(X^{ab^{1+d}}\) for bit \(d\).
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
000010001100100100111011000101011110
100000000010001101101110101110000110
010101100011000011100000011100010110
\end{Verbatim}
Check orders projectively. If \((XY)^7=\lambda I\) the unique order-seven lift is \(\lambda^{-1}XY\). Its fixed dimensions are respectively \(3,3,9\). For the first line \(XYXY^2\) has order 13 and
\[
 abbabbababbababbababbabbababbabbabbababbabbab
\]
has order 11 with letters now meaning \(X,Y\) projectively. Hence it lies in the candidate entry. There are only two seven-classes, so the second product lies in the same class by the third test. The first elements are conjugate and the second identical. Closure upstairs in the second case gives 504 elements including three scalars, hence order 168 downstairs. In particular this is disjoint from all earlier images. Conjugate to the prescribed product \(z\), then conjugate by powers of \(z\) to get seven distinct pairs: a repetition would force both entries to commute with \(z\), hence with one another.

\subsection{Conclusion of the count}
The first two lower bounds would leave precisely the threshold. Even one new pair suffices. With one, or with all seven, the respective upper bounds are
\[
128968-84672-37240-1=7055,\qquad 128968-84672-37240-7=7049.
\]
Both are less than 7056. Projection now excludes strict generation in any central cover as well.

\section{From relations to generation}\label{tests}
\subsection{Two modules and the subgroup theorems}
Use the diagram with edges \(13,34,45,56,24\). In fundamental-weight coordinates the rows of the Cartan matrix are the simple roots. Close the first fundamental weight under simple reflections. Each of the 27 weights has multiplicity one, and simple strings have length at most one. On the weight basis \(e_i\) raises a weight by the \(i\)-th simple root when possible and kills it otherwise. The lowering matrix is its transpose. This is the simply connected model of \cite[Definitions 2.2, 3.4, Theorem 4.11 and Example 5.8(a)]{Ge}. Weyl conjugation gives the other directions, with signs immaterial in characteristic two. Weight differences span the root lattice and the first weight generates the quotient of the weight lattice by it. Hence the centre acts faithfully, the six coroot diagonals are independent and the 72 root directions have mutually disjoint off-diagonal supports. Conjugation on this subspace of endomorphisms recovers the adjoint action even in characteristic three.

We use \cite[Theorem 1.1, \S7, Tables 2,3,9,10, Appendix A and erratum]{Cr} for maximal subgroups of the simple groups. Extensions by a graph automorphism can have additional maximal subgroups which are irrelevant here. A normalizer of a proper nontrivial smooth connected subgroup preserves its Lie algebra. For maximal rank we use the full normalizers in \cite[main theorem and Tables 5.1,5.2]{LSS}. For an inseparable central isogeny take the reduced identity component of the inverse image in the simply connected group before factoring out the Lie centre. The positive-dimensional sources in Sections 7--9 have dimensions between 6 and 62, so this still gives a nonzero proper invariant subspace after removing at most one dimension. Adjoint irreducibility modulo the centre rules these out. Finite exceptions and subfields require different tests.

\subsection{Trace and inversion}
Given \(X^2=Y^3=(XY)^7=I\), put
\[
P=XY,\qquad P'=XY^2,\qquad W=PP',\qquad T=\operatorname{tr}_{27}W.
\]
Since \(XWX=W^{-1}\), a central power \(W^j\) equals its inverse and is trivial by oddness of the centre.
\begin{lemma}\label{trace}
If \(T\) generates \(k\) over the prime field, the image of \(\langle X,Y\rangle\) lies in no split or twisted subfield normalizer. For twisted targets only subfields of odd prime index need be checked. A field-generating adjoint trace of any word also suffices.
\end{lemma}
\begin{proof}
Remove soluble outer quotients by perfectness. After common geometric conjugation the subfield pair is fixed by the smaller Frobenius, possibly composed with the graph automorphism. Uniqueness of the lifts of orders two and seven holds also on geometric points. So that endomorphism fixes \(X,P\), hence \(Y\). The graph interchanges the minimal module and its dual, preserving the trace of a word conjugate to its inverse. The adjoint action merely changes basis. Thus the relevant trace lies in the smaller field, a contradiction. The twisted subfield entries have the same sign and odd prime index.
\end{proof}

\subsection{Compression}
\begin{lemma}\label{compress}
Suppose the associative algebra generated by the group contains a projection \(P_0\) of rank \(r\). Stack \(r\) independent rows and columns of it into \(R,C\). If rows of \(Rw\), columns of \(wC\), and matrices \(RwC\), for words \(w\), span the dual, the original space, and the \(r\)-square matrices respectively, the algebra is the full matrix algebra.
\end{lemma}
\begin{proof}
The map \(R\) has kernel \(\ker P_0\), while \(\operatorname{im} C=\operatorname{im}P_0\), so \(RC\) is invertible and \(P_0=C(RC)^{-1}R\). Sandwiching words by \(P_0\) spans all \(CAR\). Taking matrix units for \(A\) and multiplying on both sides by words spans all outer products. This argument survives extension of scalars. The last test implies independence of the rows and columns chosen. We use linear combinations only for irreducibility.
\end{proof}

\section{Twisted groups in characteristic two}\label{teven}
\subsection{A rational pair}
Let \(q=2^f,\ f\ge2,\ \sigma=\tau F_q\). In this section \(T\) is a parameter and \(h\) a trace. Use column vectors and the weight model of Section~\ref{tests}. Sort all roots lexicographically by simple-root coordinates starting at index zero. The matrix \(u_i(v)\) for root \(r_i\) sends \(e_\lambda\) to \(e_\lambda+ve_{\lambda+r_i}\) if \(\langle\lambda,r_i^\vee\rangle=-1\), fixing other vectors. Generate the root list by reflecting the six simple roots. Write \([i]=u_i(1)\), with lists multiplied from left to right. For \(\bar i\) obtained by interchanging positions 1 and 6, 3 and 5, set \(b_i=[i]\) if fixed and \([i][\bar i]\) otherwise. In the latter case the roots are orthogonal. Use
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
J = 45 36 12 41 68 61 54 62 52 4 3 3 60 35 54 5 42 8 63 60 2 12 7 27 38
    11 64 70 1 22 24 37 31 48 4 20 49 8 31 21 71 70 33 44 7 1 38 25 30
K = 46 39 32 29 34 25 32 15 35 29 34 32 46 25 32 29 34 32 36 56 15 35 29 34 32 25
\end{Verbatim}
Put \(B=b_{j_1}\cdots b_{j_{49}},\ A=[k_1]\cdots[k_{26}]\) in list order, including repetitions. Write \(U_{\pm i}(v)=u_j(v)\) when \(r_j=\pm\alpha_i\). For the simple roots numbered from one, write \(n_i=U_i(1)U_{-i}(1)U_i(1)\). Define
\[
x_* = A^{-1} B^{-1} U_1(1)U_6(1)U_2(1) B A,\qquad y=A^{-1}(n_1n_6n_3n_5n_4n_2)^4 A.
\]
Replacing each factor by its graph image and multiplying gives these same two matrices. Their entries are binary.

Take \(T^q=T+1\), so \(T\in\mathbb F_{q^2}\setminus k\), and put
\[
D=T^2+T,\qquad a=(T+1)/D,\qquad c=1/D.
\]
Then \(a^q=a+c,\ c^q=c,\ a^2+ac+c=0\). Starting at the identity, multiply on the \emph{left} in the following order:
\[
\begin{array}{c|ccccccccccccc}
 i&49&52&54&55&61&62&63&64&66&67&68&70&71\\
 v&a+c&a+c&a+c&a+c&a&a&c&a&c&a&c&c&c
\end{array}
\]
For the resulting product \(u(T)\), take \(x=u(T)x_*,y\).

The highest root is \(\theta=(1,2,2,3,2,1)\). The first twelve roots in the array have grade one against its coroot and the last has grade two. The minimal module has only grades \(-1,0,1\). Thus any triple product of the increments vanishes. To compute \(X=D^2 x\), use \(I+D^{-1}m_iN_i\) with \(N_i=u_i(1)-I,\ m_i=T,T+1,1\) as appropriate. In the ordered product retain zero, one or two increments, multiplying by \(D^2,D,1\), respectively. Over \(\mathbb F_2[T]\) this gives degree at most four and the following coefficient checks:
\[
D^2\tau(x(T+1))=X,\qquad X^2=D^4 I,\qquad y^3=I,\qquad (X y)^7=D^{14} I.
\]
In the first check substitute \(T+1\) in the parameters and replace the roots by their graph images before clearing denominators. In the last, compare every coefficient of each of the 729 entries. As \(D(T+1)=D(T)\), these identities imply \(\sigma x=x\) and the triangle relations in \(S\). With \(s=xy,t=xy^2\), the same multiplication gives
\[
h=\operatorname{tr}_{27}(st)=\frac{T^2+T^3+T^5+T^6}{D^4}=\frac{1+D}{D^2}=c+c^2.
\]
At the four-element point \(h=1\), which suffices since no odd prime index subfield exists.

\subsection{Sufficient conditions}
We claim it suffices that the adjoint action of \(H=\langle x,y\rangle\) be absolutely irreducible and \(h\notin\mathbb F_{2^{f/r}}\) for every odd prime \(r\mid f\). Indeed apply \cite[pp.~3,8,64--65,69 and erratum (iii)]{Cr}. The differential of the central isogeny is an isomorphism here. In Table 3 the even-characteristic exceptions occur only at two. The four parabolics of Table 10 preserve proper Lie subalgebras. The maximal rank groups of connected types
\[
 D_5T_1,\quad A_1A_5,\quad A_2^3,\quad D_4T_2
\]
have dimensions \(46,38,24,30\); the full finite normalizers preserve these Lie algebras by \cite[pp.~297,322--323]{LSS}. This includes permutation twists, \(\mathrm{PSU}_3(q^3).3\) and triality. The two torus normalizers preserve six-spaces. The \(F_4\) and unitary times \(G_2\) entries preserve Lie algebras of dimensions 52 and 22. The isolated \(G_2\) requires residues \(3,5,6\) modulo seven, impossible here. The remaining symplectic, single three-dimensional and exceptional three-local entries require odd characteristic or \(q=2\).

For \(q=q_0^r\) the subfield simple group has cyclic extension of order at most three and \((\tau F_{q_0})^r=\tau F_q\). Perfectness puts the image in the simple group and the lift in the smaller simply connected group after geometric conjugation. Hence \(h\in\mathbb F_{q_0^2}\cap k=\mathbb F_{q_0}\), excluded. Lemma~\ref{lift} now gives the assertion on both levels.

\subsection{Three finite rank tests}
Put \(A=\operatorname{Ad}x,\ B=\operatorname{Ad}y,\ Z=AB,\ W=AB^2,\ P=\sum_{i=0}^6Z^i\). This is a projection of rank twelve on \(D\ne0\). Indeed the coefficients of the characteristic polynomial of \(Z\) take only finitely many values on a connected open set, hence are constant. The seventh roots are distinct and we can read the rank at the four-element point below.

Take twelve rows \(R\) and columns \(C\) of \(P\), keeping independent ones in order. Test the row and column spans of \(Rw(A,B),w(A,B)C\) for dimension 78 by closing successively under each letter (or its transpose), taking a basis after each layer. For \(Rw(Z,W)C\) enumerate by length, flatten and test rank 144. Initial and final \(Z\)'s can be dropped as \(PZ=ZP=P\). Apply Lemma~\ref{compress}. For reproduction, express \(xMx,yMy^2\) on the 72 root increments and six coroot diagonals, checking all coordinates on substitution. We obtain \(A=D^{-4}A_0\) with numerator degree at most eight and constant \(B\).

\subsection{One specialization controls the tail}
At the first point \(T^4+T+1=0\) the three ranks are attained at lengths at most \(4,5,11\). Fix any independent witnesses there. Each occurrence of \(A,Z,W\) costs at most eight in both numerator and denominator, and \(P\) costs 48. Use a common denominator \(D^{4m}\) for the word alone at length at most \(m\), padding shorter words. With projection rows or columns attached use \(D^{4(m+6)}\) for \(Rw,wC\) and \(D^{4(m+12)}\) for \(RwC\). The product of the three minor numerators is nonzero of degree at most
\[
78(48+8\cdot4)+78(48+8\cdot5)+144(96+8\cdot11)=39600.
\]
There are \(q\) distinct solutions of \(T^q+T=1\) in the quadratic extension, none poles. Each \(h\) has at most four preimages by \(hD^2=1+D\). Thus the total loss is at most
\[
39600+4\sum_{r\mid f,\ r\ {\rm odd\ prime}}2^{f/r}\ \le\ 39600+4 f\, 2^{f/3}\ <\ 2^f\qquad(f\ge16).
\]
The last inequality holds at 16 and the two ratios to \(2^f\) decrease thereafter. Choosing the first solution passing all tests in any polynomial-basis order terminates.

\subsection{Small exponents}
The integers encode full binary moduli, constant bit first, with \(T\) the residue of the variable. Verify degree \(2f\), coprimality to \(T^{2^j}+T\) for \(1\le j\le f\), the twist relation and inversions. For \(f\ge3\) the binary Frobenius orbit of \(h\) has length \(f\).
\begin{center}\small\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccc}\toprule
\(f\) & Moduli in order & Lengths\\\midrule
2 & 19 & 4, 5, 11\\
3 & 109 & 4, 5, 12\\
4--8 & 379, 1891, 4897, 27329, 97939 & 4, 5, 11\\
9--12 & 460545, 1184535, 7105663, 23685139 & 4, 5, 11\\
13--16 & 125267987, 322117759, 1789575169, 6442352919 & 4, 5, 11\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}
The ranks are \(78,78,144\). Reducing the third length to ten and eleven for \(f=2,3\), respectively, gives only 101 and 143. The last row also checks the start of the uniform range.

\section{A smooth branch for the split groups in characteristic two}\label{seven}
The parameter of the previous section satisfies \(T^q=T+1\). For split groups we use a different curve. Its rational base point itself generates a proper subgroup.

\subsection{Two representations of one pair}
Write \(q=2^f,\ f\ge2\), and use row vectors acting on the right in this section. The diagram has edges \(13,34,24,45,56\). In fundamental-weight coordinates the simple roots \(a_i\) are the Cartan rows. Order positive roots \(\sum c_i a_i\) increasingly by
\[
\bigl(\textstyle\sum c_i,c_6,c_5,c_4,c_3,c_2,c_1\bigr)
\]
and append their negatives in the same order to give \(r_0,\ldots,r_{71}\). Sort the Weyl orbit of the first fundamental weight lexicographically. On this basis of the minuscule module \(M\) use
\[
e_\lambda U_r(t)=e_\lambda+t e_{\lambda+r}
\]
where a missing weight gives zero. The orbit generates the full weight lattice, so this gives the faithful simply connected model of \cite[Theorem 4.11 and Example 5.8(a)]{Ge}. Passing to the contragredient row convention is harmless since root elements are involutions for nonzero parameters. The representatives
\[
n_i=U_{a_i}(1)U_{-a_i}(1)U_{a_i}(1)
\]
permute the weights and conjugation gives the formula for every root.
On the adjoint module \(L\) append the six simple coroots to the ordered root basis. With \(H_r=\sum c_i H_i\) use \cite[Lemma 6, p.~16]{St}
\[
\begin{aligned}
 e_r U_r(t)&=e_r,\\
 e_{-r}U_r(t)&=e_{-r}+tH_r+t^2e_r,\\
 e_bU_r(t)&=e_b+t e_{b+r}\quad(b\ne\pm r),\\
 H_iU_r(t)&=H_i+t\langle r,a_i^\vee\rangle e_r .
\end{aligned}
\]
with the same zero convention. Each update uses the old row throughout, including just one quadratic term. Put
\[
\mathcal I=(0,1,6,16,21,25,26,28,29,31,32,33,35),\qquad U(t)=\prod_{j=1}^{13}U_{r_{\mathcal I_j}}(t_j).
\]
For a constant root word \(B\) take
\[
X=B U(t)B^{-1},\qquad Y_+=(n_1n_2n_3n_4n_5n_6)^4,\qquad Y_-=Y_+^{-1},\qquad Z_\pm=XY_\pm.
\]
No two distinct roots in the list sum to a root, so the factors commute and \(X^2=1\). The image positions of the weight rows under \(Y_+\) are
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
18 25 19 14 26 22 4 20 15 5 16 10 7 1 23 17 11 8 24 21 12 2 9 3 0 13 6
\end{Verbatim}
giving nine 3-cycles. Put \(Y=Y_+\). The letters 0 and 1 mean \(XY,XY^2\), respectively. To check the reverse orientation replace \(Y\) by its inverse throughout.

\subsection{The maximal subgroups and the field of four elements}
Use \cite[Theorem 1.1, Tables 2 and 9, \S7 and Appendix A]{Cr} for the simple group, including all simple-group rows regardless of extension conditions. In \(\mathbb F_4\) write \(2=u,\ 3=u+1,\ u^2+u+1=0\). Each entry \((i,b)\) of \(K4\) contributes \(U_{r_i}(b)\) to \(B\) in order.
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
t    1 3 2 1 1 2 2 2 3 3 3 0 2
K4   (32,2) (19,2) (14,3) (27,2) (6,2) (39,1) (40,3) (65,1)
     (67,3) (10,3) (59,1) (26,1) (5,3) (44,2) (49,3)
\end{Verbatim}
Multiplication on \(M\) gives the triangle relations and ranks \(12,18,24\) after subtraction of the identity. In both orientations the orders are
\begin{center}\small\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccccc}\toprule
Word & Upstairs & Downstairs & Divisor \(\ell\) & Order of \(4\bmod\ell\)\\\midrule
1100 & 241 & 241 & 241 & 12\\
101010100 & 4161 & 1387 & 19 & 9\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}
To reproduce, substitute \(\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)\) for \(u\), check the power \(m\) and the powers \(m/\ell\) for each prime divisor of each proposed order \(m\). For the second word \(4161=3\cdot19\cdot73\) and the 1387th power is a nonidentity central scalar.
A maximal subgroup would need both 241 and 19. Even including \(J_3,\mathrm{PSL}_2(11),\mathrm{PSL}_2(19)\) in Table 2 in view of the discussion on p.~66 gives no 241. The parabolics, \(A_1A_5\), ordinary and quadratically twisted \(A_2^3\), split \(D_4T_2\), torus normalizers, \(A_2G_2\) and \(G_2\) have no 241 by their factors of degrees at most eight. The cyclic permutation of three factors uses degrees \(3,6,9\). Triality with its torus and \(F_4\) lack 19 since \(q^8+q^4+1\mid q^{12}-1\) and the degrees for \(F_4\) are \(2,6,8,12\). Both binary subfield types lack 241 since 2 has order 24 modulo 241, whereas degrees \(2,5,6,8,9,12\) even with the sign changes at 5 and 9 require exponents at most 18. The outer factors add no missing primes. This proves generation on both levels.

\begin{lemma}\label{splitrec}
For \(f\ge3\) the triangle relations, absolute irreducibility on \(L\) and \(\mathbb F_2(h)=\mathbb F_q\), with \(h=\operatorname{tr}_L(Z_+Z_-)\), imply generation on both levels.
\end{lemma}
\begin{proof}
The even exceptions of Table 2 stop at four. The special 3-local row requires a prime field of characteristic at least five. The symplectic and extra linear and unitary rows in Table 9 also fail the characteristic conditions. For positive-dimensional groups, including the permuted factors, triality, both torus normalizers and the single \(G_2\), the normalizer preserves the Lie algebra of the reduced identity component. Its dimension lies strictly between 0 and 78. The central isogeny is separable. See also \cite[pp.~297, 322--323]{LSS}. For subfield groups perfectness removes the soluble extension. The standard copies are fixed pointwise by the smaller Frobenius or, in the quadratic case, its product with a graph automorphism. This last acts linearly on \(L\). All \(\gcd(3,q-1,r)\) classes for \(q=q_0^r\), or \(\gcd(3,q_0-1)\) graph-twisted classes for \(q=q_0^2\), belong to the corresponding diagonal orbit by the stabilizers in Table 9. Their traces therefore lie in the smaller field.
\end{proof}

\subsection{The full seventh-power scheme}
For all remaining fields use \(B=\prod_{i\in K} U_{r_i}(1)\), with
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
K   68 58 48 17 5 25 23 26 0 14 38 33 18 29 50 9 22 42 13 45 21 61 55 7
\end{Verbatim}
At \(t^0=(1,1,0,1,1,0,0,1,1,1,0,1,1)\) one finds \(Z_+^7=1\) and the ranks
\begin{center}\small\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccccc}\toprule
Module & \(X-I\) & \(Y_+-I\) & \(Z_+-I\) & \(Z_--I\)\\\midrule
\(M\) & 12 & 18 & 24 & 24\\
\(L\) & 38 & 54 & 66 & 66\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}
\begin{lemma}
The scheme \(Z_+^7=1\) is smooth of dimension one at \(t^0\). Its unique geometric branch there defines a geometrically integral curve \(\mathcal C\) over \(\mathbb F_2\).
\end{lemma}
\begin{proof}
The translated differential of the seventh power on the smooth group is the adjoint norm of rank twelve. The conjugacy orbit has tangent image of dimension 66, already the full tangent dimension of the fibre. Thus the fibre is smooth locally cut out by twelve equations. On pulling back to thirteen parameters the local dimension is at least one. On \(M\) write \(Z_{\pm,0}=Z_\pm(t^0)\) and
\[
J_\pm=(Z_\pm^3-Z_\pm^{-4})Z_{\pm,0}^4=(Z_\pm^7-I)Z_\pm^{-4}Z_{\pm,0}^4.
\]
The multiplier equals the identity at the seed. In the ordered product of the weight shifts \(N_i\) in \(I+tN_i\), the numbers of nonzero subsequence products of lengths \(0,1,2\) are \(1,13,28\), with none of length three. In particular the degree is at most three, also for \(Z_\pm^{-1}=Y_\mp X\), and the displayed entries have degree at most twelve.
Flatten by \(27i+j\), starting at zero. At positions \(0,\ldots,9,12,54\) the derivatives of \(J_+\) in the first twelve variables are, in hexadecimal with \(t_1\) in the low bit,
\begin{verbatim}
9bb 38a 4c0 22d 860 201 e43 320 174 9d3 bf1 15c
\end{verbatim}
by
\[
\partial_j(Z_+^7)=\sum_{i=0}^{6}Z_+^i(\partial_j Z_+)Z_+^{6-i}.
\]
The determinant is one. These equations define a regular local domain of dimension one. Its quotient for the full relation still has dimension at least one, so its defining ideal in the domain is zero. Uniqueness gives descent, \(s=t_{13}+1\) is a uniformizer and B\'ezout gives
\[
d=\deg\mathcal C\le D=12^{12}=8916100448256.
\]
Although
\[
Z_-=XZ_+^{-1}X,\qquad Z_-^7-I=-XZ_+^{-7}(Z_+^7-I)X.
\]
identifies the full ideals, the selected entries require a direction check. The Jacobian ranks are
\begin{center}\small\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccc}\toprule
Positions & Forward & Reverse\\\midrule
0, 1, 2, 3, 4, 5, 6, 7, 8, 9, 12, 54 & 12 & 11\\
0, 1, 2, 3, 4, 5, 6, 7, 9, 12, 28, 86 & 10 & 12\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}
Thus use the second row for the transposed weight permutation.
\end{proof}

\subsection{Restoring the full adjoint algebra}
Now work on \(L\), setting
\[
Z=Z_+=XY,\qquad W=Z_-=XY^2,\qquad P=\sum_{i=0}^{6}Z^i,\qquad h=\operatorname{tr}(ZW).
\]
The complementary projections \(P,I-P\) have lower semicontinuous ranks of constant sum, hence \(P\) has rank twelve throughout the curve.
\begin{lemma}
Select twelve rows \(R\) and columns \(C\) of \(P\) with invertible intersection \(\Delta\), and set \(U_0=C\Delta^{-1}\). It suffices that the rows of \(Rg\) and columns of \(g'C\) span their respective spaces and that nonempty products of \(S_i=Rg_iU_0\) span the twelve-square algebra, where all the \(g\)'s are group words.
\end{lemma}
\begin{proof}
We have \(P=U_0R,\ RU_0=I\). The algebra contains
\[
Pg_{i_1}P\cdots Pg_{i_k}P=U_0S_{i_1}\cdots S_{i_k}R.
\]
and hence all \(g'CARg\) with \(A\) arbitrary. Matrix units give the required outer products.
\end{proof}
Use the first independent columns of \(P,P^{\mathsf T}\) in order, selected at the constant point in the formal case. With bits \(0011010110101\) in that order form
\[
R_0=R,\quad R_j=R_{j-1}XY^{1+b_j},\qquad C_0=C,\quad C_j=Y^{1+b_j}XC_{j-1}.
\]
Stack \(R_j,C_j^{\mathsf T}\) separately for \(0\le j\le13\) to form \(A_1,A_2\) of size \(168\times78\). For \(A_3\) use the five words
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
011010000101111
101001110111110
110101110000010
000111100101101
111111011000011
\end{Verbatim}
and flatten all products of one to three compressed factors to form a \(155\times144\) matrix.

\subsection{Finite precision and generic rank}
In \(\mathbb F_2[[s]]\) solve for each new coefficient using the constant Jacobian and the residual at that order. Through degree 63, with low bits first by degree, the thirteen entries are
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
521d984b52d0727f 1c2bedabed18325f baad21345fc8031c b1bcd1e51c1e52eb
90c1555665433eab 77a3044745572bee 5991bcb877e3b4f4 e8646469c44893c5
fb5d22fffde5e345 baf838cb71e49c21 9e14b6d66a83b5ae 8bfebafe37c1f51d 3
\end{Verbatim}
Direct substitution gives both triangle relations on both modules and the adjoint trace has code \texttt{1415004044500000}. Thus
\[
h=s^{20}+O(s^{21}).
\]
This proves nonconstancy even though first derivatives at the seed vanish. In the remaining rectangle pivot on a nonzero entry of least valuation, scale by a unit to \(s^a\), and clear its row and column using divisibility. The results are
\begin{center}\small\begin{adjustbox}{max width=\linewidth}\begin{tabular}{cccc}\toprule
Matrix & Pivots & Maximum valuation & Binary rank increments\\\midrule
\(A_1\) & 78 & 2 & 76, 76, 78, 78, 78\\
\(A_2\) & 78 & 0 & 78, 78, 78, 78, 78\\
\(A_3\) & 144 & 4 & 53, 53, 101, 101, 144\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}
Each coordinate of a kernel vector in diagonal coordinates is divisible by \(s^{64-a}\), hence the vector vanishes modulo \(s\). A Laurent null vector could be scaled to a primitive integral one, a contradiction. Equivalently expand at precisions \(k=1,\ldots,5\) using the lower triangular coefficient blocks \(A^{(i-j)}\). Their ranks are \(\sum_a\max(k-a,0)\), giving the successive increments shown.

Clear denominators by multiplying each compressed product on the right by \(\Delta\):
\[
S_{i_1}\cdots S_{i_k}\Delta=Rg_{i_1}P g_{i_2}P\cdots P g_{i_k} C,
\]
This preserves the tested span where \(\det\Delta\ne0\). Multiply a nonzero maximal minor of each of the three polynomial tests by \(\det\Delta\) to get a single function \(F\) nonzero generically. Each adjoint root factor has degree at most two. Hence \(X,Z,W\) have degree at most 26 and \(P\) at most \(6\cdot26\), giving
\[
\deg F\le26\bigl\{2\cdot78(6+13)+144[6+3(15+6)]+12\cdot6\bigr\}=337272<2^{22},\qquad \deg h\le52.
\]

\subsection{Counting and the finite interval}
For the smooth projective normalization the genus satisfies
\[
2g\le(d-1)(d-2)\le D^2.
\]
Indeed a general hyperplane cuts \(d\) distinct smooth points. Multiplication by its form is injective in the homogeneous coordinate ring. Its Hilbert function increments are at least \(\min(j+1,d)\) in degree \(j\), by evaluating powers of a ratio of two linear forms separating those points. Summing and comparing with Riemann--Roch on the normalization proves the inequality.
Hasse--Weil \cite[Corollary 7.2.1]{Poon} gives at least \(q+1-D^2\sqrt q\) points. Lose at most \(D\) at infinity and \(2^{22}D\) on \(F=0\). Fewer than \(2\sqrt q\) trace values lie in proper subfields, each costing at most \(52D\) by nonconstancy and degree. We retain at least
\[
q+1-(D^2+104D)\sqrt q-(1+2^{22})D.
\]
For \(f\ge180\) this is positive since
\[
(2^{90}-D^2-104D)2^{90}>(1+2^{22})D.
\]
Apply Lemma~\ref{splitrec} at that very point.

Table B of the numerical supplement contains the remaining 177 inputs. Each row gives decimal \(f,b\) and thirteen hexadecimal parameters for modulus \(u^f+b(u)\), low bit first. For example
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
3 3 6 2 4 1 6 5 1 0 0 3 0 7 4
\end{Verbatim}
has \(h=u\). Check consecutive exponents \(3,\ldots,179\), parameter bounds \(<2^f\) and coprimality of the modulus with \(u^{2^j}-u\) for \(1\le j\le\lfloor f/2\rfloor\). On each row check all three relations in dimensions 27 and 78, rank twelve of \(P\), invertibility of the intersection and \(P=U_0R\). The three ranks are \(78,78,144\) and the first positive return under squaring of \(h\) is \(f\) in every row. These direct certificates need no membership test on the curve.

\section{A common model in characteristics three and five}
Return to columns, in lexicographic weight order. Write \(A\) for the Cartan matrix, \(\theta=(1,2,2,3,2,1)^\top\) for the highest root in simple coordinates and \(h=\theta^\vee(-1)\). Its sign on weight \(w\) is \((-1)^{w\theta}\). Use \(n_i=(I+e_i)(I-e_i^\top)(I+e_i)\). Choose the twenty root vectors \(V_j\) with labels \(v\theta=1\), specifying order and signs separately for each type. Set
\[
N=\sum_{j=0}^{19}d_j V_j,\qquad X(d)=(I+N+N^2/2)h.
\]
The grading has only levels \(-1,0,1\). Triple products vanish and each \(V_j^2=0\). Multiply \(I+d_jV_j/2\) once in forward and once in reverse order. Each ordered quadratic cross term occurs with coefficient \(1/2\). This proves membership and independence of simultaneous reordering. Conjugation by \(h\) negates \(N\), proving involutivity. Any twisted Frobenius permuting the weighted terms fixes \(X\). Write \(P=XY,\ Q_0=XY^2,\ W=PQ_0,\ T=\operatorname{tr}_{27}(W)\).

\begin{lemma}\label{prime}
For a triangle pair in the simply connected group the following divisors of the order of the same generated subgroup suffice for generation.
\[
\begin{array}{c|c|ccc}
 &\text{prime bounds}&\operatorname{ord}_r(q)&\operatorname{ord}_s(q)&\text{extra condition}\\\hline
 +& r\ge19,\ s>19&9&12&\operatorname{ord}_s(p)=12f\\
 -&r,s>19&18&10\text{ or }12&\operatorname{ord}_r(p)=18f
\end{array}
\]
\end{lemma}
\begin{proof}
Both primes survive projection. In \cite[Tables 2 and 9]{Cr} the parabolics, \(A_1A_5\), ordinary and quadratic \(A_2^3\), both orthogonal groups with tori, torus normalizers and \(F_4,C_4,G_2,A_2G_2,A_2\) have no prime of order nine for \(q\). In particular the triality factor divides \(q^{12}-1\), and the quadratic linear group uses degrees 4 and 6. The cyclic permutation gives \(\mathrm{PSL}_3(q^3).3\) with degrees 6 and 9, excluding \(s\). Special local and constant groups lack \(s\). For a split subfield of index at least two the order for \(p\) is at most \(6f\), and for a quadratic graph subfield at most \(9f\).
For the twisted case use \cite[Tables 3 and 10]{Cr}. The constant groups lack \(r\). The parabolic, orthogonal, two-by-six, noncyclic triple, triality, torus and lower rank geometric rows use \(q^i-1\) with \(i\le12\) for large nondefining primes. The subfield index \(\ell\) is an odd prime and the order for \(p\) at most \(18f/\ell\). Finally \(\mathrm{PSU}_3(q^3).3\) uses \(q^6-1,q^9+1\), excluding \(s\). Apply Lemma~\ref{lift}.
\end{proof}

\subsection{Testing one entry}
Given \(D^N=1\) and \(c\mid N\), a value of the upper left entry of \(D^{N/c}\) (meaning a value different from 1) witnesses some prime divisor of \(c\) in the order of \(D\). Impose the same order \(m\) of base \(z\) at every prime of \(c\) by
\[
z^m\equiv1\pmod c,\qquad \gcd(c,z^j-1)=1\quad(j\mid m,\ j<m).
\]
For a primality check completely factor \(c-1\) recursively and find, for every prime \(a\mid c-1\), a witness \(v\) with \(v^{c-1}=1\bmod c\) and \(\gcd(v^{(c-1)/a}-1,c)=1\). Every prime divisor then has multiplicative group of order divisible by \(c-1\).
Replace field entries by multiplication matrices in the specified power basis. For dimension \(n\) find a monic recurrence of degree at most \(n\) from the first \(2n\) terms of \(u_j=(D^j)_{00}\). Check the first \(n\) residuals directly. They vanish forever by Cayley--Hamilton applied to the residual sequence. Reduce the desired monomial modulo the recurrence and pair its coefficients with the initial terms.

\section{Split groups in characteristics three and five}
Take \(Y=(n_1n_2n_3n_4n_5n_6)^4\), of cube one by signed permutation multiplication even in characteristic three. Sort the twenty roots lexicographically in fundamental coordinates. For nonsimple positive \(v\) take the first \(i\) with \(v_i=1\) and set \(V(v)=[e_i,V(v-A_i)]\) using Cartan row \(A_i\). All structure constants here are signs. In this section and the large-characteristic sections 1 means \(P\), 0 means \(Q_0\).
\begin{lemma}\label{seed}
Let \(n=77,78\) respectively be the dimension of the Lie algebra modulo its centre. At a generating prime-field seed one can choose \(n^2\) words, the \(i\)-th of length at most \(i-1\), with nonzero flattened determinant on this quotient. Wherever it stays nonzero, for \(f\ge3\) and \(T\) of full field degree, the pair generates.
\end{lemma}
\begin{proof}
On each root group interpolate at \(0,1,-1\) in the quadratic adjoint action to recover the bracket. The Cartan ranks are 5 and 6 and the 72 root labels remain distinct and nonzero modulo each prime, as is checked by closing the Cartan rows under reflections. In the simultaneous weight decomposition, one root line gives all by Weyl transitivity and opposite brackets then give everything. A submodule in the Cartan part alone brackets trivially with all roots and vanishes in the quotient. Burnside's theorem now gives the determinant. The span by increasing length grows at each step until full since equality gives closure under both generators.
For positive-dimensional rows take the reduced identity component of the geometric simply connected preimage. Its dimension is between 6 and 62, so its invariant Lie space stays nonzero and proper on the quotient even in characteristic three. The special local row requires a prime field and the exceptional rows stop at quadratic fields. Use Lemma~\ref{trace} for subfields.
\end{proof}

\subsection{Seeds and finite certificates}
Represent \(a+bi\) over \(\mathbb F_3\), \(i^2=-1\), by \(a+3b\). The point over three requires its own check even though generation there is known from \cite[Lemma 37]{Pi}.
\begin{center}\small\begin{adjustbox}{max width=\linewidth}\begin{tabular}{cccc}\toprule
\(q\) & Digits of \(d\) & Word and \(r\) & Word and \(s\)\\\midrule
3 & 01000002020202201221 & 11000010001011010101111100011001110, 757 & 100000110001100110111, 73\\
5 & 04120000303421030021 & 01110111100101010001, 19 & 10000001000011110100010101, 601\\
9 & 03486507873118572640 & 00110101011101, 19 & 00101110001110001111, 6481\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}
Verify the triangle and nontriviality. With \(b_q=p^6\prod_{j=2,5,6,8,9,12}(q^j-1)\), check \(U^{b_q}=I\) for each word directly. The first nonzero entry of \(U^{b_q/l}-I\) in zero-based row, column, value format is
\[
\begin{array}{c|cc}q&l=r&l=s\\\hline 3&(0,2,1)&(0,0,1)\\5&(0,1,3)&(0,0,2)\\9&(0,1,2)&(0,5,1)\end{array}
\]
The last case uses 54 prime coordinates, real parts first. The orders are nine and twelve with \(\operatorname{ord}_{6481}(3)=24\).
Table C contains the fifteen exponents \(3\) through \(17\) for three and thirteen exponents \(2\) through \(14\) for five. Use the ascending lower coefficients of each monic irreducible modulus, the residue variable for the Laurent formula below at three and twenty power-basis coordinates at five. Check irreducibility, the triangle and both words by the entry test with
\[
N=|S|=q^{36}\prod_{j\in\{2,5,6,8,9,12\}}(q^j-1).
\]
The primes exceed 19 and satisfy Lemma~\ref{prime}. For \(t^3+2t^2+t+1\) over three the primes are \(433,530713\) with entries \(0,2\). For \(t^2+3t+4\) over five they are \(5167,390001\) with entries \(3,2\).

\subsection{Laurent parameters in characteristic three}
For \(t\ne0\) use the following rows of five digits per parameter as coefficients of \(t^{-3},t^{-2},t^{-1},1,t\).
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
00000 00200 00000 00000 00000
00000 22000 22100 11000 00100
00121 00001 00000 00001 21102
22110 00010 10011 00202 00010
\end{Verbatim}
Putting \(A(t)=t^6X\), convolution gives
\[
\begin{aligned} A^2&=t^{12}I,\qquad (AY)^7=t^{42}I,\\ T&=2t^{-6}+t^{-5}+2t^{-4}+t^{-3}+2t^{-2}+2t^{-1}+2. \end{aligned}
\]
Indeed if \(N_j=[t^j]t^3N\) with zero extension, then \(A_k=(\delta_{k6}I+N_{k-3}+2\sum_{i+j=k}N_iN_j)h\). The nonzero counts through degree eight are \(0,0,6,41,46,61,76,36,0\). At \(t=-1\) we recover the ternary seed. On the Lie algebra conjugation has numerator \(A(\cdot)A\) of degree at most sixteen, also after passage to fixed quotient coordinates. Clearing each determinant row separately costs at most
\[
16\sum_{j=0}^{78^2-1}j=296071776.
\]
zeros. Trace fibres have at most six elements. Allowing sixteen and at most \(f\sqrt q\) proper-subfield values leaves
\[
q-1-296071776-16f\sqrt q.
\]
which is \(85680008\) at \(f=18\) and positive thereafter by decreasing relative losses.

\subsection{A curve of small degree in characteristic five}
Table D has twenty columns \(d(s)\) from constant term (the quinary seed) through degree 1699. The finite identities are
\[
P(d(s))^4-(Y^{-1}X(d(s)))^3\equiv0\pmod {s^{1700}},\quad d'_0(0)=4,\quad T'(0)=3.
\]
Apply \(Xv=hv+N(hv)+3N(N(hv))\) to each of the 27 basis vectors in the indicated products, truncating after every multiplication. Subtracting constant terms, the columns have rank eight with basis \(u\) of indices \(0,1,3,4,5,8,11,12\). Express \(d=d(0)+Lu\) by elimination. Let \(U\) be the span of those eight series and \(H_*\) the span of products of the degrees shown, taken modulo \(s^{1700}\).
\[
\begin{array}{c|rrr}
\text{degrees}&\dim H_*&\dim(H_*+U)&\dim(H_*\cap U)\\\hline
2&34&36&6\\
2,3&88&89&7
\end{array}
\]
The intersection counts independent linear parts completable to vanishing relations. Pick six quadrics and one further polynomial of degree at most three with independent differentials. They cut out a smooth curve germ through zero, whose unique geometric component descends to the prime field and satisfies
\[
\deg C\le D=2^6\cdot3=192.
\]
The parameter has order one by \(d'_0(0)=4\). Thus a degree-eight entry of \(P^4-(Y^{-1}X)^3\) vanishes to order at least 1700, exceeding \(8D=1536\). By B\'ezout all entries vanish identically, giving the full relation. The trace is nonconstant.
On the normalization \(2g\le(D-1)(D-2)\) by Section~\ref{seven}. Lose \(D\) points at infinity. Adjoint entries have degree at most four so Lemma~\ref{seed} gives determinant degree at most
\[
B=4\sum_{j=0}^{78^2-1}j=74017944.
\]
Each forbidden trace costs at most \(4D\) points. Since \(\sum_{j=1}^{\lfloor f/2\rfloor}p^j<2\sqrt q\), Hasse--Weil leaves at least
\[
q+1-\big((D-1)(D-2)+8D\big)\sqrt q-D(1+B).
\]
At \(5^{15}\) the two losses are \(37826\sqrt q\) and \(14211445440\), less in sum than \(q\) by squaring. Relative losses decrease thereafter.

\section{Twisted groups in characteristics three and five}
\subsection{Three starting fields}
With \(\tau=(1\,6)(3\,5)\) choose
\[
Y=(n_1n_6n_3n_5n_2n_4)^4.
\]
Each swapped pair commutes, so \(\tau\) fixes \(Y\). Signed permutation multiplication gives \(Y^3=I\). Here 1 and 2 mean \(XY\) and \(XY^2\).
\begin{center}\small\begin{adjustbox}{max width=\linewidth}\begin{tabular}{cccc}\toprule
\(q\) & First word, order & Second word, order & Primes\\\midrule
3 & 112121122, 703 & 1121212, 183 & 37, 61\\
5 & 1121212, 15501 & 12, 601 & 5167, 601\\
9 & 21122122111112212112122221121, 530713 & 112212, 6481 & 530713, 6481\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}
In each case the actual orders of \(X,Y,XY\) are \(2,3,7\). Verify every word order \(d\) by powers \(d,d/\ell\) for all primes \(\ell\mid d\). At five the first word to power 5167 is a nontrivial central scalar of order three. At nine, 3 has order 36 modulo 530713. These tests give Lemma~\ref{prime}.

For three start with \(X=\prod_{i=1,3,4,5,6}\alpha_i^\vee(-1)\). A digit string denotes a right-nested bracket \(E_{id}=[e_i,E_d], E_i=e_i\), using the same order under the graph automorphism. The root strings have unit structure constants. Read the following strings and parameters left to right.
\begin{Verbatim}[fontsize=\small]
6 2 56 24 456 245 3456 2345 42345 123456 1423456 15423456 315423456 4315423456
3 2  8  1   2   6    5    0     1      1       2        1         2          1
\end{Verbatim}
Decode \(a+3b\) as \(t=a+bj,\ j^2=-1\). For each column set \(g=I+tE_d\), append \(I+t^3E_{\tau d}\) if the two root matrices differ and replace \(X\) by \(gXg^{-1}\). Distinct partners commute and coincident ones have base-field parameters.
For five and nine, and for the curves below, use instead
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
2 24 245 2456 2345 23456 42345 423456 123456 5423456 1423456 15423456 315423456 4315423456
\end{Verbatim}
Insert the digitwise graph image immediately after each distinct representative when different. This gives \(V_0,\ldots,V_{19}\), the pairs beginning at \(2,4,7,10,13,16\). Take the palindromic formula with conjugate partners. Read \(a+qb\) as \(a+bj\), where \(j^2=2\) at five and \(j^2=1+i\) at nine, with the earlier encoding for \(i\).
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
9   0 2 15 24 22 13 0 70 52 8 19 10 6 52 70 3 28 55 7 7
5   3 2 21 6 4 4 2 12 17 4 3 3 0 13 18 3 2 2 4 3
\end{Verbatim}

\subsection{First-order recovery of the full matrix algebra}
On the Lie algebra modulo its centre let \(A,B\) be the actions of \(X,Y\). At a smooth point with parameter \(t\), lift the eigenlines for a simple eigenvalue of \(J\) formally. On columns use
\[
\widehat A=\begin{pmatrix}A_0&0\\ A'_0&A_0\end{pmatrix},\qquad \widehat B=\operatorname{diag}(B,B),
\]
and on the left use the same construction after transposing the individual coefficients. Solve
\((J_0-\lambda_0I)v_1=-(J'_0-\lambda'_0I)v_0\) and its dual. In the examples \(\lambda'_0=0\) and the constant left-right pairings are 1 and 3 with suitable scaling. The left and right nullities are one, so nonzero pairing proves simplicity.
Starting with the lifted column take a basis of \(E,\widehat BE,\widehat B^2E\), then adjoin the image under \(\widehat A\) and repeat. For the current stack \((E_0,E_1)^\top\) of blocks take a kernel basis \(K\) of \(E_0\). Report depth in occurrences of \(A\) followed by the ranks of \(E_0,E_1K,[E_0,E_1K]\), respectively.
\begin{center}\small\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccccc}\toprule
\(p\) & \(J\) & Eigenvalue & Right & Left\\\midrule
3 & \(A+BA+B^2+2BAB\) & 0 & 6, 25, 52, 77 & 7, 25, 52, 77\\
5 & \(2A+2B+3AB+4BA\) & 1 & 6, 52, 26, 78 & 6, 52, 26, 78\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}
The last rank is essential. Keep independent constant columns and divide combinations cancelling to order zero by \(t\). This operation is available over the Laurent field and reduction yields precisely the combined space. Thus both eigenline orbits span generically. The simple projection is polynomial in \(J\) of degree at most \(n-1\) by the characteristic polynomial. Its left and right translates span the full algebra by outer products, using at most \(6+76+7=6+77+6=89\) occurrences of \(A\). A nonzero determinant of \(n^2\) flattened words therefore loses at most \(89bn^2\) points if the entries of \(A\) have common pole divisor of degree \(b\).

Use \cite[Tables 3 and 10]{Cr}. The prime-field exceptions disappear, positive-dimensional rows are excluded as in Section~\ref{tests} (the cubic unitary row has geometric envelope of type \(A_2^3\)), and by Lemma~\ref{trace} only odd prime subfield indices matter, costing fewer than \(2q^{1/3}\) trace values.

\subsection{Explicit curves}
Take \(t=\kappa z\) with \(0\ne\kappa,\ \kappa^q=-\kappa\) and \(z\) rational over the base. This twists the equations without changing geometric genus. At three put
\[
S(a)=1+a-a^2+a^4-a^5+a^6,\qquad T(a)=a-a^2+a^3-a^4.
\]
\[
u^2=S(a),\quad t^2=T(a),\quad b=-a^2,\quad d=2(u+1+a^2+a^3),\quad c=a^2+a^3-d.
\]
Require \(a,u\) in the base field. Combine these rows with coefficients \(1,a,b,c,d,t\) in order.
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
1 2 1 1 2 2 1 1 1 2 0 0 1 0 0 1 0 0 0 2
1 0 0 0 0 0 0 1 1 0 0 0 0 1 1 0 2 2 2 2
0 0 0 0 0 0 1 0 0 0 2 2 0 2 2 0 0 0 0 0
0 0 0 0 0 0 0 0 0 1 0 0 0 0 0 0 0 0 0 0
0 0 0 0 0 0 0 0 0 0 0 0 1 0 0 0 0 0 0 0
0 0 1 2 0 0 0 0 0 0 0 0 0 2 1 0 0 0 0 0
\end{Verbatim}
The last row is graph-odd and the first five graph-even. At five use
\[
t^2=3a(a+2)(a^2+2a-1)=4a+4a^2+2a^3+3a^4,\qquad a^q=a,\quad t^q=-t,\quad a\ne-1.
\]
and combine the rows with \(1,a,a^2,a^3,t,at\), dividing by \(1+a\).
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
2 4 1 1 0 0 2 4 4 4 2 2 1 0 0 3 4 4 0 0
2 0 3 3 2 2 2 1 1 0 2 2 1 3 3 4 4 4 4 1
0 1 2 2 3 3 0 3 3 4 0 0 0 3 3 4 0 0 1 1
0 0 0 0 3 3 0 3 3 3 0 0 0 0 0 2 0 0 3 0
0 0 0 0 4 1 0 4 1 0 0 0 0 0 0 0 0 0 0 0
0 0 0 0 1 4 0 1 4 0 0 0 0 0 0 0 1 4 0 0
\end{Verbatim}
The last two rows change sign. To check the entire triangle use the free bases \(1,u,t,ut\) and \(1,t\) respectively, reducing squares after each multiplication. At three \(X^2-I,(XY)^7-I\) have all coefficients zero. At five for \(A_0=(1+a)^2X\) one obtains \(A_0^2=(1+a)^4I,\ (A_0Y)^7=(1+a)^{14}I\).

At three the product \(S(a)T(a)\) is squarefree, giving independent square classes and ten branch values each contributing two. Infinity is unramified. Thus \(2g-2=-8+20=12\). Use the first rank test at \(a=t=0,u=-1\). At each of the four infinite points \(a,u,t\) have pole orders \(1,3,2\). Weight three in \(N\) occurs only in directions 9 and 12. Reduction in \(N^2\) gives zero in weight six, so \(X\) has pole order at most five and its action at most ten. The word trace (distinct from the polynomial \(T(a)\)) is
\[
T=a+a^3+a^4+a^5+a^6+(1+a-a^3)u.
\]
Elimination of \(u\) gives a nonzero polynomial of degree at most twelve per trace. Simultaneous cancellation of both coefficients counts at least twice, allowing both \(u\)'s. Including \(t\) gives at most 24 points. We retain at least
\[
q+1-14\sqrt q-4-4\cdot10\cdot89\cdot77^2-48q^{1/3}.
\]
which at \(3^{16}\) leaves \(21812632\) even using \(3^6\) for the cube-root bound.

At five the squarefree quartic gives genus one. Use the second rank test at \(a=t=0\). Each trace has at most sixteen preimages by
\[
T=\frac{2+2a+3a^2+2a^4+4a^6+a^7+2a^8}{(1+a)^4}.
\]
At the two points at infinity the coefficient pole orders are at most two, and above \(-1\) at most one. The palindromic formula and conjugation each double the order, giving \(b\le24\). Thus at least
\[
q+1-2\sqrt q-4-24\cdot89\cdot78^2-32q^{1/3}.
\]
points remain. At \(5^{11}\), using 48 instead of 32 and bounds \(5^6,5^4\), we retain \(35771448\). In both cases relative losses decrease.

\subsection{Remaining finite tests}
Table E covers exponents \(3\) through 15 at three and \(2\) through 10 at five. Verify irreducibility, the square root \(u\) when required, nonsquareness of \(t^2\) and all actual orders. Restrict scalars in basis \(1,a,\ldots,a^{f-1},t,ta,\ldots,ta^{f-1}\) per weight. With \(D=q^{36}\prod_{i=2,5,6,8,9,12}(q^i-(-1)^i)\), strip small and wrong-order factors from \(q^6-q^3+1,q^4-q^2+1\). Check each remaining \(c>1\) divides \(D\), has no prime divisor at most 19 and passes the order test of Section 7 with \((z,m)=(p,18f),(q,12)\), respectively. In dimension \(54f\) the recurrence gives a value different from one for the entry of each word to power \(D/c\). For example use lower modulus coefficients \((2,1,1)\) and \(u=a^2\) at 27, and \((2,1)\) at 25.
\begin{center}\small\begin{adjustbox}{max width=\linewidth}\begin{tabular}{cccccc}\toprule
Field & Order for \(q\) & \(c\) & Word & Degree & Entry\\\midrule
27 & 18 & 387400807 & 1212122212 & 162 & 0\\
27 & 12 & 530713 & 121112211211222222222121221221 & 162 & 2\\
25 & 18 & 244125001 & 121211122221111222221221122212 & 108 & 2\\
25 & 12 & 390001 & 222221121112211122211222121112122 & 48 & 2\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}
The order ten alternative was used over three. These checks finish the two small odd characteristics.

\section{Two descents from a common quartic}\label{quartic}
Let \(p\ge11\). We use the six-dimensional construction of \cite[Lemma F]{six}, making explicit which initial involution is used and proving rationality separately for each form. As before, 1 denotes \(XY\) and 0 denotes \(XY^2\).

\subsection{Thirty elementary directions}
Renumber the chain \(0,1,2,3,4\) and attach 5 to 2, so the old labels are \(1,3,4,5,6,2\). Start with weight \((1,0,0,0,0,0)\). Scan in discovery order, subtracting the corresponding Cartan row at coordinates equal to one in increasing index order. Append each new weight once. The raising matrix has the old label for its row and the lowered label for its column.
For a nonsingular symmetric three-square matrix \(H\) set
\[
B_H=\begin{pmatrix}0&H\\-H&0\end{pmatrix},\qquad V=k^3\oplus k^3,\qquad \mathcal V=V\oplus V\oplus\bigwedge^2 V.
\]
Write the first twelve coordinates as four triples \(x_1,\ldots,x_4\), the exterior part as \((u,A,v)\), with the two exterior triples ordered \(12,-02,01\) and \(A_{ij}\) the coefficient at \(e_i\wedge e_{3+j}\) using zero-based indices. Put
\[
\delta(A)=(A_{12}-A_{21},A_{20}-A_{02},A_{01}-A_{10})^\top,\qquad K(w)=\begin{pmatrix}0&w_2&-w_1\\-w_2&0&w_0\\w_1&-w_0&0\end{pmatrix}.
\]
Define \(Y(H)\) by
\[
\begin{aligned}x'_1&=(x_1+3x_4)/4-H^{-1}\delta(A)/2,&x'_4&=(3x_1+x_4)/4+H^{-1}\delta(A)/2,\\x'_2&=-x_2/2-H^{-1}v,&x'_3&=-x_3/2+H^{-1}u,\\u'&=-u/2-3Hx_3/4,&v'&=-v/2+3Hx_2/4,\\A'&=(A+3A^\top)/4+3K(H(x_1-x_4))/8.\end{aligned}
\]
Convert back to lexicographic exterior order for ordinary minors.

In the unfolded model set
\[
n(e)=(I+e)(I-e^\top)(I+e),\quad c(e)=(I+e/2)n(e)(I+e/2).
\]
Take \(a=n(e_5)^2,\ b=n(e_2)^2,\ Y_0=c(e_1)c(e_3)c(e_5)\). The last three directions are nonadjacent. Reorder by the six nonzero rows of \(e_2\), their corresponding columns and the remaining fifteen positions. Then \(b=\operatorname{diag}(-I_{12},I_{15})\). For reverse identity \(J_j\) write
\[
B_0=\operatorname{diag}(1,-1,1,-1,1,-1)J_6,\qquad M_0=\operatorname{diag}(-1,1,1,-1,-1,1).
\]
The rows \(2,7,8,16,17,23\) of \(a\) have diagonal \(1,-1,-1,1,1,-1\). Thus \(M_0\) is the negative of its first block. The corresponding matrix of \cite[Section 3.2]{six} has the opposite sign, since the starting point there is \(ab\). In the initial coordinates below,
\[
a=X(M_0),\qquad ab=X(-M_0)=X(M_0^{\mathrm F})
\]
Negation leaves the exterior square unchanged. Let \(T_0\) be the signed permutation with one-based signed column numbers in successive rows
\[
1,\ 2,\ -3,\ -6,\ -4,\ 7,\ 8,\ 5,\ 10,\ 11,\ -9,\ -13,\ -12,\ 14,\ 15.
\]

\begin{lemma}\label{sixdim}
In one base-field basis, every involution \(M\) with eigenspaces of dimension three gives a pair of group elements
\[
X(M)=\operatorname{diag}\left(-M,M,-\bigwedge\nolimits^2(J^{-1}M^\top J)\right),\qquad Y=Y(I_3),\qquad J=\begin{pmatrix}0&I_3\\-I_3&0\end{pmatrix}.
\]
with \(bXb=X,\ bYb=Y^{-1}\).
\end{lemma}
\begin{proof}
Form the 36 positive roots by the bracket recursion and append transposes. Of these matrices \(Z_\alpha\), precisely thirty have nonzero leading six-square block \(r\), giving every signed off-diagonal direction once. The entry check, with exterior minors in lexicographic order, is
\[
I+Z_\alpha=\operatorname{diag}\left(I+r,I+r,T_0\bigwedge\nolimits^2\!\big(B_0^{-1}(I-r^\top)B_0\big)T_0^{-1}\right).
\]
The analogous blocks \(-M_0,M_0,-T_0\wedge^2(B_0^{-1}M_0^\top B_0)T_0^{-1}\) give \(a\) exactly, and \(\det T_0=-1\). These checks compare 729 integer entries per matrix. Replacing \(r\) by \(tr\) adds no quadratic term since it has rank one. Thus over every extension, in exterior coordinates we have
\[
S\longmapsto\operatorname{diag}\left(S,S,\bigwedge\nolimits^2(B_0^{-1}S^{-\top}B_0)\right),\qquad S\in\mathrm{SL}_6(q).
\]
The only nonzero entries of \(R\) from Lemma F are \(9/8\) at \((1,4),(3,5),(5,6)\) and \(3/2\) at \((2,1),(4,2),(6,3)\), indexed from one. Then
\[
\det R=19683/4096,\qquad R^\top B_0 R=-\tfrac{27}{16}B_{J_3},\qquad B_H=\begin{pmatrix}0&H\\-H&0\end{pmatrix}.
\]
Changing basis by \(\operatorname{diag}(R,R,T_0\wedge^2 R)\) gives \(Y(H_0)\) with \(H_0=8J_3/9\). Choose \(D_3^\top H_0D_3=cI\) by similarity of nonsingular ternary forms over the finite field. With \(D=D_3\oplus D_3\), use \(D,D,(c/\det D_3)\wedge^2D\) on the three blocks as in Lemma F. The scalar corrects both cross terms. The alternating form is proportional to \(J\) and the second generator becomes \(Y(I_3)\). Every balanced involution is conjugate to the initial one by a determinant-one matrix, by scaling within one eigenspace. Use the embedded group to conjugate the first element alone. The assertions for \(b\) follow by blocks and Lemma F.
\end{proof}

\subsection{The quartic and split descent}
Use
\[
u^2=Q(s)=387420489s^4-699560064s^2+258707456,\qquad w=\frac{(19683s^2-102592)u}{2^{12}3^{10}7^2}.
\]
Table F consists of 666 rationals encoded by numerator and positive denominator, polynomials in ascending order. First come nine coefficients of \(w^2\), then nine of \(D(s)\), then for each of the 36 entries in row order eleven of \(a_{ij}\) and seven of \(b_{ij}\). Set
\[
M_{ij}=-\frac{a_{ij}+wb_{ij}}{D},\qquad L=2^{11}3^{45}5^2\cdot7,\qquad m=LD.
\]
Require \(m(s)\ne0\). With weights one and two for \(s,u\), reduction of \(u^2\) does not increase weight. The matrices \(mM,m^2X,8Y\) are integral of weights at most \(10,20,0\). The identities are
\[
\begin{aligned} M^2&=I,\qquad \operatorname{tr}M=0,\qquad X^2=Y^3=(XY)^7=I,\\ \operatorname{tr}P&=-1,\qquad T=\frac{29}{18}-\frac{2187}{896}s^2. \end{aligned}
\]
Indeed put \(P_*=8m^2XY,\ R_*=64m^2Y^2X\). After checking squares and cubes use
\[
64P_*^4=m^2R_*^3.
\]
for \(P^4=P^{-3}\). All cleared differences have weight at most eighty. At each integer \(s=0,\ldots,80\) multiply pairs by \((a,b)(c,d)=(ac+Q(s)bd,ad+bc)\), retaining both coordinates even at square values. All differences give zero in each coordinate. Interpolation proves the integral identities and hence their reductions. Trace zero forces equal multiplicities as \(p>6\). Lemma~\ref{sixdim} gives a split pair when \(s,u\in k\).

\subsection{A simultaneous twisted descent}
Denote the embedded group map by
\[
\iota(A)=\operatorname{diag}(A,A,\wedge^2(J^{-1}A^{-\mathsf T}J)).
\]
The graph action is \((0\,4)(1\,3)\), fixing \(a,b,Y_0\) by folding. On the thirty directions before base change its action is \(r\mapsto-B_0^{-1}r^{\mathsf T}B_0\). To check, conjugate the six pairs of simple operators by Weyl words and their diagram images in parallel. Deduplicate by absolute support and keep those commuting with \(b\) with nonzero leading block. Comparing this block gives the indicated signed units. The identities on root groups are polynomial in the root parameter, so the same embedding and graph action apply over the algebraic closure. After changing basis \(\tau(\iota(A))=\iota(J^{-1}A^{-\mathsf T}J)\). Since the initial transformed block \(M'_0\) equals \(-J^{-1}(M'_0)^\top J\), transporting along its conjugacy orbit gives
\[
\tau(X(M))=X(T(M)),\qquad T(M)=-J^{-1}M^{\mathsf T}J=JM^{\mathsf T}J.
\]
Here \(T(M)\) is a matrix operation, distinct from the scalar word trace \(T\).

Put \(d(G_0)=\operatorname{diag}(G_0,G_0)\). For \(G_0\in\mathrm{SL}_3\), \(\iota(d(G_0))\) centralizes \(Y\), as one verifies on six elementary directions at \(0,1,-1\) in identities of degree at most two. With \(V\) the lower right three-square block of \(T(M)\), set \(v=(81,-9,1)^{\mathsf T}\), \(C=[v,Vv,V^2v]\). Then
\[
T(M(s,u))d(C)=d(C)M(-s,u).
\]
For \(C_*=m^2C\) the columns have weights at most \(16,18,20\). Verify at \(s=0,\ldots,40\) the following cleared identity of weight at most 38:
\[
m(-s)[m(s)T(M(s,u))]d(C_*)=m(s)d(C_*)[m(-s)M(-s,u)].
\]
The determinant has weight at most 54. Writing it as \(c_0+c_1u\), its norm \(c_0^2-Qc_1^2\) has degree 102 and content \(2^{116}3^{88}7^9\). Thus it stays nonzero as a function in all target characteristics.

First take \(M(s,u)\) over \(\mathbb F_{q^2}\) with \(s^q=-s,\ u^q=u\), both denominators and \(\det C\) nonzero. Only now in the algebraic closure choose \(\lambda^3\det C=1\). Put \(k_1=\iota(d(\lambda C))\). Scaling preserves the intertwiner and determinant one ensures centralization. For the ordered pair \(z=(X,Y)\) we have \(\tau(z)=k_1F_q(z)k_1^{-1}\), whence \(F(z)=\tau(k_1)^{-1}z\tau(k_1)\). Lang--Steinberg \cite[pp.~24--26]{LS} supplies \(g^{-1}F(g)=\tau(k_1)\). Thus \(gzg^{-1}\in S^2\) with the same \(g\) for both generators. All rank, power and trace tests may be made before descent.

\section{Excluding proper images in both forms}
\begin{proposition}\label{good}
For a pair of Section~\ref{quartic} put \(B=\sum_{i=0}^6P^i\). The following four conditions together imply generation.
\begin{enumerate}
\item \(B\) has rank three. Choose three independent rows \(U\) and columns \(C\). Over all words \(v\) including the empty word, the rows of \(Uv\), columns of \(vC\) and matrices \(UvC\) span the dual space, natural space and three-square algebra respectively.
\item The word \texttt{01001100101010} and its reversal have different traces.
\item \(W^j\ne I\) for \(j=6,7,9,13\).
\item \(\mathbb F_p(T)=\mathbb F_q\).
\end{enumerate}
\end{proposition}
\begin{proof}
Write \(B=CR_1U\) with \(R_1\) invertible. The \(BvB\) span \(C\operatorname{Mat}_3 U\). Left and right translates supply every outer product, giving absolute irreducibility. Invert a word, conjugate by \(b\) and cyclically move the terminal \(X\) to obtain the reversal. Thus the module is not self-dual. Lemma~\ref{trace} treats subfields and central powers. We use \cite[Tables 2, 3, 9 and 10]{Cr}.

Parabolics preserve the highest grading space of a coweight. The root lattice indices for \(A_1A_5,A_2^3\) are two and three by Cartan determinants \(12,27,3\). Weight differences generate the full root lattice, so at least two subsystem cosets occur. The sums of weight spaces per coset are invariant for the subsystem, and perfectness kills permutations of at most three summands. This includes the cubic linear and unitary rows and the mixed twisted row \(e.(\mathrm{PSL}_3(q^2)\times\mathrm{PSL}_3(q)).e.2\), geometrically three spaces of dimension nine. A positive-dimensional central torus, including in \(D_5T_1\) and the \(D_4\) cases, cannot be entirely scalar by faithfulness and finite centre. Its weight decomposition contradicts irreducibility after removing soluble component groups. A pure torus normalizer has Weyl quotient of order dividing 51840 with no seven, so the triangle image there is trivial.

After removal of soluble extensions and central scalars we can test connected geometric subgroups on simple modules. Types \(F_4,C_4,G_2\) have longest Weyl element \(-1\), giving self-duality. For \(A_2G_2\) both tensor factors must be nontrivial. The \(G_2\) factor would have dimension three or nine. By the tensor product theorem and linkage \cite{J}, a nonzero weight has orbit at least six, so up to a twist only a restricted weight is possible. Interior orbits have twelve elements. A multiple of a fundamental weight of coefficient at least two gives a second nonzero orbit of smaller norm by lowering once. The two fundamental dimensions in the bottom alcove are seven and fourteen.

For a single \(A_2\) take restricted highest weight \((a,b)\) with \(a\ge b\) up to duality. For \(a+b\le p-2\),
\[
\dim L(a,b)=\frac{(a+1)(b+1)(a+b+2)}2.
\]
Only dimensions three (natural or dual) and 27 (weight \((2,2)\)) are nontrivial divisors of 27 here. Otherwise lower by the first simple root \(i\) times and then the second \(j\) times. Distinct weights occur for
\[
0\le i\le a,\qquad 0\le j\le (b+i)\bmod p.
\]
since raising back by divided powers gives nonzero coefficient \(\binom{b+i}j\binom ai\). For \(a\ge6\) the first seven residues are distinct, giving at least 28 weights. For \(a\le5\) necessarily \(p=11,\ a=b=5\) giving at least 51. Apart from self-duality only three twisted factors of dimension three remain. The kernel from \(\mathrm{SL}_3\) has order dividing three, so an involution lifts with order two. Its trace in each factor is \(-1\), also in the tensor product. Yet the exterior square has positive and negative multiplicities six and nine, so \(\operatorname{tr}_{27}X=3\). This includes the unitary form.

The special 3-local quotient \(\mathrm{SL}_3(3)\) has no seven. The remaining finite possibilities after soluble extensions are the Tits group and \(\mathrm{PSL}_2(r)\) for \(r=8,11,13,19\). The Tits group of order 17971200 and the rows for 11 and 19 lack seven. For 8 the orders divide \(2,7,9\) and for 13 they divide \(6,7,13\), by tori and unipotents. The third condition excludes both.
\end{proof}

\section{Choosing one point for all tests}
The discriminant of \(Q\) is
\[
2^{62}3^{50}5^2\,7^6\cdot1289.
\]
In characteristic 1289 we have
\[
Q(s)=-62s^2(s^2-596).
\]
Removing the square factor leaves a quadratic with two simple roots. The normalization thus has genus zero there and genus one elsewhere. Each curve is geometrically integral. At the two branches at infinity the pole orders of \(s,u\) are at most one and two. A nonzero function of weight \(d\) therefore costs at most \(2d\) zeros. Remove infinity and the zeros of \(m,Q\), losing at most \(2+16+4=22\), including both branches over a multiple root.

In the characteristic-zero function field \(P^7=I\) and its trace is \(-1\). The cyclotomic relation gives multiplicities three at 1 and four elsewhere. Thus the four-square minors of \(B\) vanish after clearing and reduction to the free basis, also after specialization. Rank at least three and the other tests can be imposed by the following witnesses. A letter has weight at most twenty after clearing and \(B\) at most 120.
\[
\begin{array}{l|r}
\text{witness}&\text{weight bound}\\\hline
27\ \text{rows, words of length at most four}&27(120+80)=5400\\
27\ \text{columns, same length bound}&5400\\
9\ \text{compressions, length at most seven}&9(240+140)=3420\\
\text{trace difference}&280\\
\text{one entry per power difference}&40(6+7+9+13)=1400
\end{array}
\]
The sum is 15900. For twisted points write \(s=\xi z,\ 0\ne\xi,\ \xi^q=-\xi\) with \(z,u\) rational. This preserves geometric bounds and \(m(-s)=m(s)^q\). Lose at most \(108\) more points for the intertwiner.

\subsection{Nonvanishing in every characteristic}
At \(s=2,3,4\) first select witnesses modulo 101 with \(u=24,2,13\), respectively. Take the first independent rows and columns. Traverse words by length with 1 before 0, preserving rows that increase rank after right multiplication. Do the same on transposes and flatten the compressions in the same word order. All three choices give maximum lengths \(4,4,7\). Return to \(\mathbb Z[u]/(u^2-Q(s))\) clearing by individual lengths and compute
\[
\operatorname{N}(a+bu)=a^2-Q(s)b^2,\qquad \operatorname{N}\det(A+uD)=\det\begin{pmatrix}A&Q(s)D\\D&A\end{pmatrix}.
\]
For each power difference use the first entry of nonzero norm in row order. Let \(R_s\) be the absolute product of all witness norms times \(m(s)Q(s)\). Their bit lengths are \(264576,279926,290979\) and removing the indicated prime powers gives
\[
\gcd(R_2,R_3,R_4)=2^{a}3^{b}5^{c}7^{d},\qquad a,b,c,d\ge0.
\]
Thus a whole set survives at each prime, without requiring a square value at the test argument.
The trace is affine in \(s^2\) with nonzero slope, so a forbidden trace costs at most four points. Removing fewer than \(2\sqrt q\) such fibres, Hasse--Weil leaves at least
\[
q+1-10\sqrt q-22-31800-108=q+1-10\sqrt q-31930.
\]
At 34000 even bounding the square root by 185 leaves 221. The bound increases thereafter.

\subsection{Finite inputs below 34000}
For each form separately generate all \(11\le p<34000\) prime and \(p^f<34000\). There are 3634 prime fields and \(38,7,2\) of degrees two, three and four. Tables G and H give one point each per field. Check the moduli by irreducibility, the curve and denominators, the triangle, Proposition~\ref{good} and all descent conditions.
In G a prime row gives \(p,1,s,u\) and a basis flag. Extension rows give \(p,f\), the complete ascending modulus, power-basis coordinates for \(s,u\) and the flag. By default take the first three rows and columns. For rows and transposed columns use the first list below, for compressions the second.
\[
\begin{aligned} &\varepsilon,\ 0,\ 01,\ 00,\ 011,\ 010,\ 001,\ 000,\ 0111,\\ &\varepsilon,\ 0,\ 00,\ 010,\ 0100,\ 01100,\ 01010,\ 01000,\ 0110100. \end{aligned}
\]
Restriction by multiplication matrices gives targets \(27f,27f,9f\) with the three block rows of a compression juxtaposed. For flag one use independent rows and columns and close under both letters. If needed close the three juxtaposed rows of \(Uv\) to rank \(81f\), then multiply by \(C\). Only \(17,29,43,8609\) use this option.
In H a prime row supplies \(p,1,a,u\) and the flag. Test nonsquareness of \(a\) and use \(s^2=a\) in basis \(1,s\). For extensions the modulus has degree \(2f\). Check \(s\ne0,\ s^q=-s,\ u^q=u\) and the actual intertwiner identity with nonsingular \(C\). The three ranks are \(54f,54f,18f\) and the alternative target \(162f\). Only \(11,41,14083\) use variable bases. These tests give all 3681 rows in each form and finish Theorem~\ref{main}.

\appendix
\section{Words distinguishing the Fischer images}\label{words}
For the two AtlasRep permutations of degree 3510, expand each hexadecimal integer to the given number of bits, ignoring whitespace on continuation lines and padding on the left. Read from the high bit. A bit \(d\) contributes \(b^{1+d}a\) to \(w_i\) in order. Use \(X^{w_i}=w_i^{-1}Xw_i\).
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
0 301 16b026e286e2f004a3301412649ddb730b1afa5c9f8d7c5d938a8f83becbf265ce0e1b
        ee94cc
 1 574 2d604dc50dc5e00946602824c93bb6e61635f4b93f1af8bb27151f077d97e4cb9c1c3
        7dd29997091e717c0ecb4deeba68f2beab3601b6a92386c823f2a9c18e36bfa9f17a
        9d526b1
 2 413 da9b43648e8371409088e1db076b1deb807e5cc2e79253b555b1eb615ea9dccc383c6
        4e70b99fd9a8b4d9143eb7462b7bb7fcdc
 3 455 4d626e3d9a4c6be836c9c86494842d495e3442da9dee5673b8d7c10a452d18347d635
        f293cf5ddf8ce97acf2afa220bd7a9fbb2f40b44d8a3f
 5 504 10c571040b223956770a15840850d859e96fd6d103da08d97da17461a9e79131767b0
        caa9689bf5de23e15d57166c4a4e1605b14b4405ef6025d0943b5412b
 6 574 4315c4102c88e559dc28561021436167a5bf5b440f682365f685d186a79e44c5d9ec3
        2aa5a26fd7788f85755c59b129385816c52d1017bd80974250ed504ac17e37e6ec99
        fea285
 7 476 68e45f3fee2f86622be8ee410dc8382d433c366c8390aa19b39b2dde14fb65b7c737a
        bf742c485ab141153b567477cd0795c11df3c855e921e61275
 8 623 34722f9ff717c33115f4772086e41c16a19e1b3641c8550cd9cd96ef0a7db2dbe39bd
        5fba16242d58a08a9dab3a3be683cae08ef9e42af490f3093ad9f2dd12278c917359
        f877fa392f8a4696693
 9 196 8ea0b82d4744bbdadad81841f35801876c692dd85a4c0f9b2
10 427 2a3ff0007360b0daf084178ecd7cd3c9b3e70ace892ac6b8cf7fc2d683072a5ec3070
        bbdbdcd448d9ba565a70f61291fdbbab500a0e
11 196 79d3bc6b56173265b423782c62257356b016912413369dae8
12 623 34722f9ff717c33115f4772086e41c16a19e1b3641c8550cd9cd96ef0a7db2dbe39bd
        5fba16242d58a08a9dab3a3be683cae08ef9e42af490f3093ad9f2dd12278c917359
        f877fa392f8a4696693
\end{Verbatim}
The fifteen test words of Section~\ref{binary}, including the witnesses for 11 and 13, are in the following order.
\begin{Verbatim}[fontsize=\footnotesize,breaklines=true]
ttttssssssssssststs
ssssttstttsstssstst
sttttssstttsstsssts
ttttsttttttstttssss
ttttstttssttststttt
ttttsstttstsstsssts
tsssstssssttttsstst
tsttttsstttstttssss
tttttstsststsststst
tttstssststssttssst
sststsstttsttsststt
tsssstttttsstssttst
tstttsttstttttsttts
tssststtstsssststts
ttssststtssttstssts
\end{Verbatim}

\section{Computational inputs}
The two representations used at the binary point are identified in \cite{tab}. The numerical supplement gives Table B (177 rows), C (15 and 13 rows), D (1700 rows of twenty coefficients), E (13 and 9 rows), F (666 rational numbers), G and H (3681 points each). Table E uses only accepted rows. These are finite inputs to the indicated identities, rank calculations and word tests. Completeness refers to the index sets of fields. One verified point per field suffices and no assertion of exhaustive parameter search is needed. The proofs for the infinite ranges use nonzero functions and point bounds in addition to finite identities. The supplement is separate from the typesetting source. The external group representations and character tables are required independently.
\section*{Acknowledgement}
OpenAI Codex assisted with mathematical exploration, proof development, code, checks, and preparation of the English text.

\end{document}